\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Total vertex product irregularity strength of regular graphs}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\pd}{\operatorname{pd}}
\newcommand{\tvps}{\operatorname{tvps}}
\newcommand{\ps}{\operatorname{ps}}
\newcommand{\Prob}{\operatorname{P}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Product irregularity strength of regular graphs]{Total vertex product irregularity strength of regular graphs}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Label the vertices and edges of a graph with numbers from $\{1,\dots,s\}$ such that the products of the label of a
vertex and the labels of its edges are different for all vertices. The least possible $s$ is the total vertex product
irregularity strength $\operatorname{tvps}(G)$. Anholcer, Emadi and Mojdeh conjectured that
$\operatorname{tvps}(G)\le c\,n^{1/(d+1)}\ln n$ with a constant $c$ for all $d$-regular graphs $G$ of order $n$, and asked
for two lower bounds of nearly this size. We show that the conjecture is true for every fixed $d$, even with
$(\ln n)^{d/(d+1)}(\ln\ln n)^{1/2}$ in place of $\ln n$. So the lower bound with the factor $\ln n/\ln\ln n$ is false for
every $d$. The one with $\ln\ln n$ holds for every fixed $d$, by theorems of Ford and Koukoulopoulos on multiplication
tables, and for cycles these theorems give the order of magnitude. If $c$ must not depend on $d$, the conjecture is false: a
constant exists for $d$ up to the order of $\ln n/\ln\ln n$ and for $d\ge(\ln n)^{1+\varepsilon}$, but not in between. The
conjecture itself for fixed $d$, and for $d$ up to the order of $\ln n/\ln\ln n$, also follows in a few lines from a theorem of Aigner, Triesch and Tuza (1992)
on multisets of labels. The upper bounds come from random labels, the local lemma and Eulerian circuits.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The labeling}

Let $G$ be a finite simple graph. A \emph{labeling} gives every vertex and every edge a number
$w(\cdot)\in\{1,2,\dots,s\}$. The \emph{product degree} of a vertex $v$ is the product of its own label and the labels of all
edges at $v$,
\[
  \pd(v)=w(v)\prod_{e\ni v}w(e).
\]
The labeling is \emph{product-irregular} if the product degrees of all vertices are different. The least $s$ for which there
is such a labeling is the \emph{total vertex product irregularity strength} $\tvps(G)$. It was introduced by Anholcer, Emadi
and Mojdeh \cite{AEM}. The older parameter $\ps(G)$ of Anholcer \cite{Anholcer} is defined in the same way with labels on the
edges only.

For example, this is a product-irregular labeling of the complete graph $K_4$ with the labels $1$ (thin) and $2$ (thick):
\begin{center}
\begin{tikzpicture}[scale=0.9,every node/.style={font=\small}]
\coordinate (a) at (0,0);
\coordinate (b) at (4,0);
\coordinate (c) at (4,1.8);
\coordinate (d) at (0,1.8);
\draw[thin] (a)--(b) (a)--(c);
\draw[very thick] (a)--(d) (b)--(c) (b)--(d) (c)--(d);
\foreach \p in {a,b} {\fill[white] (\p) circle (8pt); \draw[thin] (\p) circle (8pt); \node at (\p) {$1$};}
\foreach \p in {c,d} {\fill[white] (\p) circle (8pt); \draw[very thick] (\p) circle (8pt); \node at (\p) {$2$};}
\node[left] at (-0.4,0) {$\pd(v_1)=2$};
\node[right] at (4.4,0) {$\pd(v_2)=4$};
\node[right] at (4.4,1.8) {$\pd(v_3)=8$};
\node[left] at (-0.4,1.8) {$\pd(v_4)=16$};
\end{tikzpicture}
\end{center}
This works for every complete graph. Let $v_1,\dots,v_n$ be the vertices of $K_n$, $n\ge2$. Give the edge $v_iv_j$ the label $2$ if $i+j>n$, give the vertex $v_i$ the
label $2$ if $2i>n$, and use the label $1$ otherwise. Then exactly $i$ of the labels at $v_i$ are $2$, one for every
$j\in\{1,\dots,n\}$ with $j>n-i$, so $\pd(v_i)=2^i$. Hence
\begin{equation}\label{eq:Kn}
  \tvps(K_n)=2\qquad(n\ge2).
\end{equation}
This value is known. It is quoted in \cite[page 1264]{AEM} from the work of Skowronek-Kazi\'ow. Regular graphs of small degree $d$ need
large labels, because there have to be $n$ different products of $d+1$ labels.

\subsection{The conjecture and the two problems}

Let $G$ be a $d$-regular graph with $n$ vertices. Anholcer, Emadi and Mojdeh proved that
\begin{equation}\label{eq:known}
  \tvps(G)\ge\frac{d+1}{e}\,n^{1/(d+1)}-d\qquad\text{and}\qquad\tvps(G)\le n
\end{equation}
\cite[Propositions 2.2 and 2.3]{AEM}; the second bound holds for all graphs with $n$ vertices. For cycles they found an upper
bound of the order $n^{1/3}\ln n$ \cite[Theorem 3.6]{AEM}, and there are similar bounds for toroidal grids
\cite[Theorem 4.2]{AEM}. They end their paper with two problems and a conjecture \cite[Section 6]{AEM}.

\begin{conjecture}[{\cite[Conjecture 6.3]{AEM}}]\label{conj}
There is a constant $c$ such that $\tvps(G)\le c\,n^{1/(d+1)}\ln n$ for every $d$-regular graph $G$ of order $n$.
\end{conjecture}

\begin{question}[{\cite[Problems 6.1 and 6.2]{AEM}}]\label{prob}
Is there a constant $c>0$ such that, for every $d$-regular graph $G$ of order $n$,
\[
  \text{(a)}\quad\tvps(G)\ge c\,n^{1/(d+1)}\ln\ln n,\qquad\qquad\text{(b)}\quad\tvps(G)\ge c\,n^{1/(d+1)}\,\frac{\ln n}{\ln\ln n}\,?
\]
\end{question}

In the journal and in the last version on arXiv, Problems 6.1 and 6.2 are printed with the factor $n$ and not with
$n^{1/(d+1)}$. Read in this way, the answer to both is no for a trivial reason, the second inequality in \eqref{eq:known}. The
sentences before the problems compare lower bounds $c_1n^{1/(d+1)}$ with upper bounds $c_2n^{1/(d+1)}\ln n$ and ask for better
lower bounds. So it seems clear that the exponent was lost in print, and we treat the problems in the form of
Question~\ref{prob}.

The word \emph{constant} can be read in two ways. The number $c$ may depend on $d$, so that $d$ is fixed and $n$ is large, or it
has to be the same for all $d$. The answers differ, and we give both.

\subsection{Results}

\begin{theorem}\label{thm:uniform}
Let $d\ge1$ and let $G$ be a $d$-regular graph of order $n$. Then
\[
  \tvps(G)\le15\,n^{1/(d+1)}\bigl(\ln n+(d+1)\ln(10(d+1))\bigr).
\]
\end{theorem}

So Conjecture~\ref{conj} is true for every fixed $d$. If $n\ge16$ and $d+1\le A\ln n/\ln\ln n$ with $A\ge1$, then $\ln\ln n>1$ and
$(d+1)\ln(10(d+1))\le A\,(\ln n/\ln\ln n)\,(\ln(10A)+\ln\ln n)\le A\,(1+\ln(10A))\ln n$. So for these $d$ the bound of the conjecture holds with a
constant that depends only on $A$. For $A=1$ the constant $65$ is enough.

Theorem~\ref{thm:uniform} also follows from a theorem of 1992, which the first version of this paper did not mention. Aigner, Triesch and
Tuza \cite{ATT} proved that the edges of every $r$-regular graph with $N$ vertices, $r\ge2$, can be labeled with at most
$(5e(r+1)!\,N)^{1/r}$ different labels such that the multisets of the labels at the vertices are all different. (We quote this from
Seamone and Stevens \cite[section on sequence irregularity strength]{SS} and have not seen the original.) Let $k=d+1$, take two disjoint copies of $G$, and join each vertex to
its copy by an edge. This graph is $k$-regular with $2n$ vertices. So at most $(10e(k+1)!\,n)^{1/k}$ labels suffice for it, and this is at most
$10kn^{1/k}$, because $k!\le k^k$ and $10e(k+1)\le10^k$ for $k\ge2$. Use the first primes as labels. In one of the two copies give each
vertex the label of the edge to its copy. Since different multisets of primes have different products, this is a product-irregular
labeling of $G$. Its labels are at most $p_m$ with $m=\lfloor10kn^{1/k}\rfloor$, and by \eqref{eq:prime} below this gives the bound of
Theorem~\ref{thm:uniform}. We have not found this remark in the literature, but the main step is the theorem of 1992. Our proof in
Section~\ref{sec:random} is direct, and we need its method for the next theorem.

For fixed $d$ the logarithm can be improved.

\begin{theorem}\label{thm:fixed}
For every $d\ge1$ there is a number $C_d$ such that every $d$-regular graph $G$ of order $n\ge16$ satisfies
\[
  \tvps(G)\le C_d\,n^{1/(d+1)}(\ln n)^{d/(d+1)}(\ln\ln n)^{1/2}.
\]
\end{theorem}

The right side is of smaller order than $n^{1/(d+1)}\ln n/\ln\ln n$. So the answer to Question~\ref{prob}(b) is no, for every
fixed $d$ and for all $d$-regular graphs of large order at once. The next theorem shows that the constant in
Conjecture~\ref{conj} has to depend on $d$, and for which $d$ this happens.

\begin{theorem}\label{thm:growing}
\textup{(a)} For every $c\ge1$ there is a number $n_0(c)$ with the following property. If $n\ge n_0(c)$ and
\begin{equation}\label{eq:range}
  8c\,\frac{\ln n}{\ln\ln n}\le d+1\le(\ln n)^{1+1/(20c)},
\end{equation}
then every $d$-regular graph $G$ of order $n$ satisfies $\tvps(G)>c\,n^{1/(d+1)}\ln n$.

\textup{(b)} For every $\varepsilon\in(0,1]$ there is a number $n_1(\varepsilon)$ such that every $d$-regular graph $G$ of order
$n\ge n_1(\varepsilon)$ with $d\ge(\ln n)^{1+\varepsilon}$ satisfies $\tvps(G)\le\frac{14}\varepsilon\ln n$.
\end{theorem}

For even $n$ there are $d$-regular graphs of order $n$ for all $d<n$, so by part (a) no constant works in Conjecture~\ref{conj} for all
$d$. Now let $d=d(n)$ be a function of $n$. By Theorem~\ref{thm:uniform} and part (b), the bound of the conjecture holds with some
constant if $d+1=O(\ln n/\ln\ln n)$, and also if $d\ge(\ln n)^{1+\varepsilon}$ with a fixed $\varepsilon>0$. By part (a) it fails for every
constant and all large $n$ if $d+1$ grows faster than $\ln n/\ln\ln n$ and $d\le(\ln n)^{1+o(1)}$. Our proof of part (a) needs very large $n$ and
says nothing about small graphs.

For lower bounds let $A_k(s)$ be the number of different products $m_1m_2\cdots m_k$ of $k$ integers $m_i\in\{1,\dots,s\}$. For
$k=2$ this is the number of different entries in a multiplication table, a question of Erd\H{o}s. Let
$Q(u)=\int_1^u\ln t\,dt=u\ln u-u+1$ and
\begin{equation}\label{eq:beta}
  \beta_d=\frac1{d+1}\,Q\Bigl(\frac d{\ln(d+1)}\Bigr).
\end{equation}
Since $d>\ln(d+1)$, all $\beta_d$ are positive. The first values, rounded down, are $\beta_1=0.0430$, $\beta_2=0.0900$ and
$\beta_3=0.1266$.

\begin{theorem}\label{thm:lower}
For every $d\ge1$ there is a number $c_d>0$ such that every $d$-regular graph $G$ of order $n\ge16$ satisfies
\[
  \tvps(G)\ge c_d\,n^{1/(d+1)}(\ln n)^{\beta_d}(\ln\ln n)^{3/(2(d+1))}.
\]
This is the right order if $d=1$, where $G$ consists of disjoint edges, and if $G$ is a cycle ($d=2$): in these cases
$\tvps(G)\le C\,n^{1/(d+1)}(\ln n)^{\beta_d}(\ln\ln n)^{3/(2(d+1))}$ with a number $C$ that does not depend on $n$.
\end{theorem}

So the answer to Question~\ref{prob}(a) is yes if $c$ may depend on $d$. If $c$ must not depend on $d$, the answer is no for both
parts, because of \eqref{eq:Kn}: the complete graph $K_n$ is $(n-1)$-regular, and $n^{1/n}\ln\ln n$ tends to infinity.
Table~\ref{tab:answers} collects the answers.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
bound & $c$ may depend on $d$ & the same $c$ for all $d$\\
\midrule
$\tvps(G)\le c\,n^{1/(d+1)}\ln n$ & yes, Theorem~\ref{thm:uniform} & no, Theorem~\ref{thm:growing}\\
$\tvps(G)\ge c\,n^{1/(d+1)}\ln\ln n$ & yes, Theorem~\ref{thm:lower} & no, by \eqref{eq:Kn}\\
$\tvps(G)\ge c\,n^{1/(d+1)}\ln n/\ln\ln n$ & no for every $d$, Theorem~\ref{thm:fixed} & no\\
\bottomrule
\end{tabular}
\caption{Conjecture~\ref{conj} and the two parts of Question~\ref{prob}.}
\label{tab:answers}
\end{table}

The lower bound in Theorem~\ref{thm:lower} is a direct consequence of deep theorems of Ford \cite{Ford} and Koukoulopoulos
\cite{Kouk}. That product irregularity strength is related to multiplication tables in several dimensions was observed
by Darda and Hujdurovi\'c \cite{DH} for the parameter $\ps$.

\section{Random labels}\label{sec:random}

In this section $d\ge1$, $k=d+1$, and $G$ is a $d$-regular graph of order $n$. For a vertex $u$ let $I_u$ be the set that consists of
$u$ and the $d$ edges at $u$. So $|I_u|=k$, and $\pd(u)$ is the product of the labels on $I_u$. Let $N[u]$ be the set of $u$ and
its neighbors; it also has $k$ elements.

\begin{lemma}[Local lemma, Erd\H{o}s and Lov\'asz \cite{EL}]\label{lem:local}
Let $A_1,\dots,A_M$ be events, and for every $i$ let $D_i$ be a set of indices different from $i$ such that $A_i$ is mutually
independent of the family of all $A_j$ with $j\notin D_i\cup\{i\}$. If $\Prob(A_i)<\frac12$ and
$\sum_{j\in D_i}\Prob(A_j)\le\frac14$ for all $i$, then with positive probability none of the events happens.
\end{lemma}

\begin{proof}
By the general form of the lemma \cite[Lemma 5.1.1]{AS} it is enough to find $x_i\in[0,1)$ with
$\Prob(A_i)\le x_i\prod_{j\in D_i}(1-x_j)$. Take $x_i=2\Prob(A_i)$. Then
$\prod_{j\in D_i}(1-x_j)\ge1-\sum_{j\in D_i}x_j\ge\frac12$.
\end{proof}

Let $j\ge1$ be an integer and let $T$ be a finite nonempty set of positive integers each of which is a product of exactly $j$ primes,
counted with multiplicity. For an integer $r\ge1$ let $R(r,j)=(rj)!/(j!)^r$.

\begin{lemma}\label{lem:random}
Label all vertices and edges of $G$ independently with uniformly distributed elements of $T$. For two different vertices $u,v$ let
$A_{uv}$ be the event $\pd(u)=\pd(v)$.

\textup{(a)} If $u$ and $v$ are not adjacent, then $\Prob(A_{uv})\le R(k,j)/|T|^k$. If they are adjacent, then
$\Prob(A_{uv})\le R(d,j)/|T|^d$.

\textup{(b)} If
\begin{equation}\label{eq:cond}
  2kd\,\frac{R(d,j)}{|T|^d}+2kn\,\frac{R(k,j)}{|T|^k}\le\frac14,
\end{equation}
then $G$ has a product-irregular labeling with labels in $T$.
\end{lemma}

\begin{proof}
(a) Let $r\ge1$ and let $m$ be a positive integer. We count the ordered $r$-tuples $(t_1,\dots,t_r)$ of elements of $T$ with
$t_1t_2\cdots t_r=m$. If there is one, then $m$ is a product of exactly $rj$ primes. Write them as a list $q_1,\dots,q_{rj}$. Every
such $r$-tuple comes from a way to distribute the $rj$ places of the list to the $r$ factors with $j$ places for each
factor. There are $R(r,j)$ ways to do this, so there are at most $R(r,j)$ such $r$-tuples.

Let $u,v$ be not adjacent. Then $I_u\cap I_v=\emptyset$. Whatever the labels on $I_v$ are, $\pd(u)$ is equal to their product for at most
$R(k,j)$ of the $|T|^k$ possible choices of the labels on $I_u$. Let $u,v$ be adjacent. Then $I_u$ and $I_v$ have exactly one
common element, the edge $uv$. Its label cancels: $\pd(u)=\pd(v)$ holds if and only if the products over the disjoint sets
$I_u\setminus\{uv\}$ and $I_v\setminus\{uv\}$ are equal. Both sets have $d$ elements, and the same argument gives the bound
$R(d,j)/|T|^d$.

(b) By (a) and \eqref{eq:cond} every $A_{uv}$ has probability at most $\frac1{16}$, because $2kd\ge4$ and $2kn\ge4$. The event $A_{uv}$ is
determined by the labels on $I_u\cup I_v$. So it is mutually independent of the family of all $A_{xy}$ for which $I_x\cup I_y$ and
$I_u\cup I_v$ are disjoint. Suppose that they are not disjoint. If they have a common vertex, this vertex is one of $x,y$ and one of
$u,v$. If they have a common edge, then one of $x,y$ is an end of an edge at $u$ or $v$. In both cases $x$ or $y$ is in
$N[u]\cup N[v]$, a set with at most $2k$ elements. So there are at most $2kd$ such events with $x,y$ adjacent and at most $2kn$ with
$x,y$ not adjacent. By (a) and \eqref{eq:cond} the sum of their probabilities is at most $\frac14$. Lemma~\ref{lem:local} shows that
with positive probability none of the events $A_{uv}$ happens.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
We use Lemma~\ref{lem:random} with $j=1$. Then $R(r,1)=r!$. Let $m=\lceil9kn^{1/k}\rceil$ and let $T$ be the set of the first $m$
primes. We check \eqref{eq:cond}. First,
\[
  2kn\,\frac{k!}{m^k}\le\frac{2k}{9^k}\cdot\frac{k!}{k^k}\le\frac4{81}\cdot\frac12=\frac2{81},
\]
because $k\ge2$ and both factors decrease with $k$. For $d=1$ the first term in \eqref{eq:cond} is $4/m\le\frac4{18}$, and
$\frac4{18}+\frac2{81}=\frac{20}{81}<\frac14$. For $d\ge2$ we use $d!\le d^{d-1}\le k^{d-1}$ and get
\[
  2kd\,\frac{d!}{m^d}\le\frac{2kd\,k^{d-1}}{9^dk^d}=\frac{2d}{9^d}\le\frac4{81},
\]
and $\frac4{81}+\frac2{81}<\frac14$. So there is a product-irregular labeling with labels at most $p_m$, the $m$-th prime.

Rosser and Schoenfeld \cite[(3.13)]{RS} proved $p_m<m(\ln m+\ln\ln m)$ for $m\ge6$. Here $m\ge18$. As $\ln y\le y/e$ for $y>0$, we have
$\ln\ln m\le\frac12\ln m$ and
\begin{equation}\label{eq:prime}
  p_m<\tfrac32\,m\ln m\qquad(m\ge6).
\end{equation}
Moreover $kn^{1/k}\ge2$, so $m\le9kn^{1/k}+1\le10kn^{1/k}$. Hence
\[
  p_m<15\,kn^{1/k}\ln\bigl(10kn^{1/k}\bigr)=15\,n^{1/k}\bigl(\ln n+k\ln(10k)\bigr).\qedhere
\]
\end{proof}

For Theorem~\ref{thm:fixed} we let the number of prime factors grow slowly with $n$. For $x\ge3$ and an integer $j\ge1$ let $N_j(x)$ be the
number of positive integers up to $x$ that are products of exactly $j$ primes, counted with multiplicity.

\begin{lemma}[Sathe, Selberg \cite{Selberg}]\label{lem:selberg}
There are numbers $c_0>0$ and $x_0$ such that for all $x\ge x_0$ and all integers $j$ with $1\le j\le\ln\ln x$
\[
  N_j(x)\ge c_0\,\frac x{\ln x}\,\frac{(\ln\ln x)^{j-1}}{(j-1)!}.
\]
\end{lemma}

This is a weak form of the asymptotic formula for $N_j(x)$, which holds uniformly for $1\le j\le(2-\delta)\ln\ln x$ for every fixed
$\delta>0$; see \cite[Chapter II.6]{Tenenbaum}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The number $d$ and $k=d+1$ are fixed. Let $s$ be a large integer, $L=\ln\ln s$ and $j=\lfloor L/k\rfloor$. Let $T$ be the set of the
integers up to $s$ that are products of exactly $j$ primes, so $|T|=N_j(s)$. In what follows $s$ is large enough for $L\ge2k$ and for
Lemma~\ref{lem:selberg}.

\emph{The size of $T$.} We have $j\ge L/k-1\ge L/(2k)$, so $L^{j-1}/(j-1)!=(j/L)\,L^j/j!\ge L^j/(2k\,j!)$. By $j!\le e\sqrt j\,(j/e)^j$
and $j\le L$ we get $L^j/j!\ge(eL/j)^j/(e\sqrt L)$. The derivative of $y\ln(eL/y)$ is $\ln(L/y)$, which is positive for $y<L$ and at most
$\ln(2k)$ for $y\ge L/(2k)$. Since $L/k-1\le j\le L/k$, this gives $(eL/j)^j\ge(ek)^{L/k}/(2k)$. As
$(ek)^{L/k}=(\ln s)^{(1+\ln k)/k}$, Lemma~\ref{lem:selberg} yields
\begin{equation}\label{eq:sizeT}
  |T|\ge c_1\,s\,(\ln s)^{(1+\ln k)/k-1}L^{-1/2}\qquad\text{with}\quad c_1=\frac{c_0}{4ek^2}.
\end{equation}

\emph{The condition \eqref{eq:cond}.} The number $R(k,j)$ is one of the coefficients in the expansion of the $kj$-th power of a sum of $k$
variables, so $R(k,j)\le k^{kj}\le k^L=(\ln s)^{\ln k}$, and in the same way $R(d,j)\le d^{dj}\le(\ln s)^{\ln k}$. So it is enough to have
\begin{equation}\label{eq:two}
  |T|^d\ge16kd\,(\ln s)^{\ln k}\qquad\text{and}\qquad|T|^k\ge16kn\,(\ln s)^{\ln k}.
\end{equation}
By \eqref{eq:sizeT}, $|T|\ge\sqrt s$ for large $s$, so the first inequality holds for large $s$. Also by \eqref{eq:sizeT}, the second one follows
from
\begin{equation}\label{eq:second}
  c_1^k\,s^k\,(\ln s)^{1-k}L^{-k/2}\ge16kn.
\end{equation}

\emph{The choice of $s$.} Let $s=\lceil C\,n^{1/k}(\ln n)^{(k-1)/k}(\ln\ln n)^{1/2}\rceil$ with a number $C\ge1$ that depends only on $k$. If $n$ is
large, then $s\le n^2$, so $\ln s\le2\ln n$ and $L\le\ln\ln n+\ln2\le2\ln\ln n$. The left side of \eqref{eq:second} is at least
\[
  c_1^k\,C^k\,n\,(\ln n)^{k-1}(\ln\ln n)^{k/2}\cdot(2\ln n)^{1-k}\,(2\ln\ln n)^{-k/2}=2\Bigl(\frac{c_1C}{2\sqrt2}\Bigr)^k\,n,
\]
and this is at least $16kn$ if $C=\max\{1,\,(2\sqrt2/c_1)(8k)^{1/k}\}$. So for all $n\ge n_0$ with some $n_0$ that depends only on $k$, both
inequalities in \eqref{eq:two} hold, and Lemma~\ref{lem:random} gives a labeling with labels at most $s$. For $16\le n<n_0$ we use
$\tvps(G)\le n$ and enlarge the constant.
\end{proof}

\section{Growing degree}\label{sec:growing}

\begin{proof}[Proof of Theorem~\ref{thm:growing}\textup{(a)}]
Let $N=\ln n$, $k=d+1$, $x=n^{1/k}=e^{N/k}$ and $S=c\,xN$. Suppose that $G$ is a $d$-regular graph of order $n$ with $\tvps(G)\le S$. Then there
are $n$ different products of $k$ positive integers that are at most $S$. We show that this is impossible if $N$ is large. How large $N$ has
to be depends only on $c$.

\emph{Counting products.} An integer that is at most $S$ has at most one prime factor larger than $\sqrt S$, also if prime factors are counted
with multiplicity. So a product $m$ of $k$ positive integers that are at most $S$ can be written as $m=ab$, where $b$ is a product of at most
$k$ primes from the interval $(\sqrt S,S]$, and all prime factors of $a$ are at most $\sqrt S$. Let $r=\pi(S)$ be the number of primes up to $S$. The number
$b$ is given by a multiset of at most $k$ of these primes, so there are at most $\binom{r+k}k$ possible $b$. At most $\sqrt S$ different primes
divide $a$, and the exponent of each of them is at most $\log_2m\le k\log_2S$. So there are at most $(1+k\log_2S)^{\sqrt S}$ possible $a$. Together,
\begin{equation}\label{eq:count}
  N\le\ln\binom{r+k}k+\sqrt S\,\ln(1+k\log_2S).
\end{equation}

\emph{The size of $S$ and $r$.} By \eqref{eq:range}, $N/k\le\ln N/(8c)$, so $1\le x\le N^{1/8}$ and $N\le S\le c\,N^{9/8}$. Also $k\le N^2$. So the
last term in \eqref{eq:count} is at most $\sqrt c\,N^{9/16}\ln(1+N^2\log_2(cN^{9/8}))$, and this is at most $N^{5/8}$ for large $N$. By Rosser and
Schoenfeld \cite[(3.6)]{RS}, $\pi(y)<1.26\,y/\ln y$ for $y>1$, so
\begin{equation}\label{eq:r}
  r<1.26\,\frac{c\,xN}{\ln N}.
\end{equation}

\emph{The case $k\le N/2$.} Here $x\ge e^2$, so $1<0.136\,x$. By \eqref{eq:r} and \eqref{eq:range}, $r/k<1.26\,x/8<0.158\,x$. We use
$\binom{r+k}k\le(e(r+k)/k)^k$ and $k\ln x=N$ and get
\[
  \ln\binom{r+k}k\le k\Bigl(1+\ln\Bigl(1+\frac rk\Bigr)\Bigr)<k\bigl(1+\ln(0.294\,x)\bigr)<k(\ln x-0.22)=N-0.22\,k .
\]
With \eqref{eq:count} this gives $0.22\,k<N^{5/8}$, which is false for large $N$, because $k\ge8N/\ln N$.

\emph{The case $k>N/2$.} Here $x<e^2<7.4$, and \eqref{eq:r} gives $r<r_0$ with $r_0=10\,cN/\ln N$. We use
$\binom{r+k}k=\binom{r+k}r\le(e(r+k)/r)^r$. The function $y(1+\ln(1+k/y))$ increases for $y>0$. By \eqref{eq:range},
$1+k/r_0\le1+\frac1{10}N^{1/(20c)}\ln N\le N^{1/(20c)}\ln N$ for large $N$. Hence
\[
  \ln\binom{r+k}k\le r_0\Bigl(1+\ln\Bigl(1+\frac k{r_0}\Bigr)\Bigr)\le\frac{10\,cN}{\ln N}\Bigl(1+\ln\ln N+\frac{\ln N}{20c}\Bigr)
  =\frac N2+\frac{10\,cN(1+\ln\ln N)}{\ln N}.
\]
So the right side of \eqref{eq:count} is smaller than $N$ for large $N$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:multi}
Let $r\ge m\ge1$ be integers and choose $r$ elements of a set with $m$ elements independently and uniformly at random. For all
$a_1,\dots,a_m$ the probability that the $i$-th element of the set is chosen exactly $a_i$ times for all $i$ is at most
$e\sqrt r\,(m/r)^{m/2}$.
\end{lemma}

\begin{proof}
The probability is $r!/(a_1!\cdots a_m!\,m^r)$ if $a_1+\dots+a_m=r$, and $0$ otherwise. If $a_i\ge a_j+2$, it becomes larger if we replace $a_i$ by $a_i-1$ and
$a_j$ by $a_j+1$, because it is multiplied by $a_i/(a_j+1)>1$. So it is largest if the $a_i$ differ by at most $1$. Then
$a_i\ge\lfloor r/m\rfloor\ge r/(2m)$ and $a_i\ge1$ for all $i$. We use $a!\ge\sqrt{2\pi a}\,(a/e)^a$ for $a\ge1$ and
$\prod a_i^{a_i}\ge(r/m)^r$, which holds because $a\ln a$ is convex. They give $\prod a_i!\ge(\pi r/m)^{m/2}(r/(em))^r$. With
$r!\le e\sqrt r\,(r/e)^r$ the probability is at most $e\sqrt r\,(m/(\pi r))^{m/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growing}\textup{(b)}]
Let $N=\ln n$ and $m=\lceil8N/(\varepsilon\ln N)\rceil$, and let $n$ be so large that $m\le N$. Label all vertices and edges independently with
uniformly distributed elements of the set of the first $m$ primes. Let $u,v$ be different vertices. If they are not adjacent, let $I=I_u$ and
$r=d+1$. If they are adjacent, let $I=I_u\setminus\{uv\}$ and $r=d$. As in the proof of Lemma~\ref{lem:random}(a), if the labels outside $I$ are
given, then $\pd(u)=\pd(v)$ holds for only one value of the product of the $r$ labels on $I$. This value says how often each prime occurs on $I$.
We have $n\ge r\ge N^{1+\varepsilon}\ge m$ and $m/r\le N^{-\varepsilon}$. By Lemma~\ref{lem:multi} the probability of $\pd(u)=\pd(v)$ is at most
\[
  e\sqrt r\,\Bigl(\frac mr\Bigr)^{m/2}\le e\sqrt n\,N^{-\varepsilon m/2}\le e\sqrt n\,e^{-4N}=e\,n^{-7/2}.
\]
There are fewer than $n^2/2$ pairs of vertices, and $\frac e2\,n^{-3/2}<1$. So one of the labelings is product-irregular. Its labels are at most
$p_m$. As $N/\ln N\ge e$, we have $m\ge6$ and $m\le9N/(\varepsilon\ln N)$. By \eqref{eq:prime} and $\ln m\le\ln N$ we get
$p_m<\frac32\cdot9N/\varepsilon<\frac{14}\varepsilon\ln n$.
\end{proof}

\section{Lower bounds, disjoint edges and cycles}\label{sec:lower}

We write $f(s)\asymp g(s)$ if $f(s)/g(s)$ lies between two positive constants.

\begin{theorem}[Ford {\cite[Corollary 3]{Ford}}, Koukoulopoulos {\cite[Corollary 1]{Kouk}}]\label{thm:tables}
Let $k\ge2$ be fixed. For $s\ge3$ we have
\[
  A_k(s)\asymp\frac{s^k}{(\ln s)^{Q((k-1)/\ln k)}(\ln\ln s)^{3/2}},
\]
where the constants may depend on $k$.
\end{theorem}

Ford proved the case $k=2$ in this form: the number of positive integers up to $x$ that can be written as $m_1m_2$ with
$m_1,m_2\le\sqrt x$ is $\asymp x(\ln x)^{-\delta}(\ln\ln x)^{-3/2}$ with $\delta=1-(1+\ln\ln2)/\ln2=Q(1/\ln2)\approx0.086$. Koukoulopoulos proved the
case $k\ge3$ in this form: $A_{k'+1}(s)\asymp s^{k'+1}(\ln s)^{-Q(1/\ln\rho)}(\ln\ln s)^{-3/2}$ for $k'\ge2$ and $s\ge3$, where
$\rho=(k'+1)^{1/k'}$. For $k'=k-1$ this is the formula above.

\begin{lemma}\label{lem:matching}
If $n$ is even and $A_2(s)\ge n+s$, then the graph that consists of $n/2$ disjoint edges has $\tvps\le s$.
\end{lemma}

\begin{proof}
For each of the $A_2(s)$ different products choose one way to write it as $xy$ with $x,y\in\{1,\dots,s\}$ and put it into the class of $x$.
Divide each of the at most $s$ classes into pairs, with at most one product left over. This gives at least $(A_2(s)-s)/2\ge n/2$ disjoint
pairs. Take a pair $xy$, $xy'$ for each edge, give the edge the label $x$ and its ends the labels $y$ and $y'$. All product degrees are different.
\end{proof}

\begin{lemma}\label{lem:cycle}
If $n\ge3$ and $s\le n\le A_3(s)-\frac12s^2-s$, then $\tvps(C_n)\le s$.
\end{lemma}

\begin{proof}
In this proof graphs may have loops and parallel edges, and a loop counts twice for the degree. We shall find a graph $H$ on the vertices $1,\dots,s$ with $n$ edges
and an Eulerian circuit, and a number $y(e)\in\{1,\dots,s\}$ for every edge $e$ of $H$, such that the $n$ products $x\,y(e)\,z$, where
$x$ and $z$ are the ends of $e$, are different. Let $x_0,e_1,x_1,e_2,\dots,e_n,x_n=x_0$ be the circuit. Give the $i$-th vertex of $C_n$ the label $y(e_i)$ and
the edge between the $i$-th vertex and the next one the label $x_i$. Then the $i$-th vertex has the product degree $x_{i-1}y(e_i)x_i$,
and the labeling is product-irregular.

Let $P$ be the set of all products $xyz>s$ with $x,y,z\in\{1,\dots,s\}$ and $x\ne z$. The other products of three numbers from
$\{1,\dots,s\}$ are among the numbers $1,\dots,s$ and the cubes $1,2^3,\dots,s^3$, so $|P|\ge A_3(s)-2s$. For every $p\in P$ fix such $x,y,z$ with $p=xyz$, and
let $e_p$ be an edge with the ends $x,z$ and the number $y(e_p)=y$. For $W\subseteq P$ let $H_W$ be the graph on $1,\dots,s$ with the edges
$e_p$, $p\in W$. We call $W$ \emph{good} if every component of $H_W$ that has an edge and does not contain the vertex $1$ has a vertex of odd
degree.

The empty set is good. Let $W$ be a good set such that $W\cup\{p\}$ is not good for any $p\in P\setminus W$. Let $p\in P\setminus W$ and let $a,b$ be the
ends of $e_p$. Since $W$ is good, it is the component of $H_{W\cup\{p\}}$ with the edge $e_p$ that does not contain $1$ and has no vertex of odd degree. So $a$ and $b$
are its only vertices with an odd degree in $H_W$. The number of such vertices in a component of $H_W$ is even, so $a$ and $b$ are in the same component of $H_W$. This
component determines the pair $\{a,b\}$. At most $s/2$ components of $H_W$ have an edge, because no $e_p$ is a loop, and for each pair $\{a,b\}$ there are at most $s$
products $ayb$. So $|P\setminus W|\le s^2/2$. We see that good sets of every size up to $|P|-s^2/2$ can be found by adding one element at a time to the empty set.

By our assumption $0\le n-s\le|P|-s^2/2$. Let $W$ be a good set with $n-s$ elements and let $J$ be the set of all $x\ge2$ that have odd degree in $H_W$. We add
one edge with the product $x$ for every $x\in\{1,\dots,s\}$: an edge with the ends $1,x$ and the number $1$ if $x\in J$, and a loop at $1$ with the
number $x$ if $x\notin J$. The new products $1,\dots,s$ are not in $P$. The new graph $H$ has $n$ edges. All $x\ge2$ have even degree in $H$, so $1$ has even degree, too. Every
component of $H_W$ with an edge that does not contain $1$ has a vertex in $J$, and in $H$ it is connected with $1$. So $H$ has an Eulerian circuit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $k=d+1$ and $s=\tvps(G)$. The product degrees are $n$ different products of $k$ integers from $\{1,\dots,s\}$, so
$n\le A_k(s)$. In particular $s\ge n^{1/k}$. By Theorem~\ref{thm:tables} there is a number $C$ that depends only on $k$ with
$n\le C s^k(\ln s)^{-k\beta_d}(\ln\ln s)^{-3/2}$ for $s\ge3$. For large $n$ we have $\ln s\ge\frac1k\ln n$ and $\ln\ln s\ge\frac12\ln\ln n$, and
solving for $s$ gives the lower bound. For the finitely many other $n$ it holds with a small constant, because $s\ge1$.

For the upper bounds let $k=2$ for disjoint edges and $k=3$ for cycles, let $C\ge1$ and
$s=\lceil C\,n^{1/k}(\ln n)^{\beta_{k-1}}(\ln\ln n)^{3/(2k)}\rceil$. If $n$ is large, then $s\le n$, and Theorem~\ref{thm:tables} gives
$A_k(s)\ge c's^k(\ln n)^{-k\beta_{k-1}}(\ln\ln n)^{-3/2}\ge c'C^kn$ with a number $c'>0$ that does not depend on $C$ and $n$. We choose $C$ with
$c'C^k\ge2$. For large $n$ we have $s\le n$ if $k=2$, and $\frac12s^2+s\le n$ if $k=3$. So Lemma~\ref{lem:matching} or Lemma~\ref{lem:cycle}
gives a labeling with labels at most $s$. For the finitely many other $n$ we use $\tvps(G)\le n$ and enlarge $C$.
\end{proof}

\section{Programs}\label{sec:programs}

Two Python programs without shared code, \file{verify.py} and \file{second\_check.py}, accompany this paper as ancillary files. They test the constants, the
constructions of Lemmas \ref{lem:matching} and \ref{lem:cycle} and the counting arguments on examples, and compute $\tvps$ of small graphs. For the cycles up to
$C_{10}$ they find the values of \cite[Fact 3.1]{AEM}. No proof depends on them.

\section{Open questions}\label{sec:open}

For $d\ge2$ and arbitrary $d$-regular graphs the right power of $\ln n$ is not known. It lies between $\beta_d$ and $d/(d+1)$. For disjoint edges and for
cycles the lower bound of Theorem~\ref{thm:lower} is the truth. Is this so for all $d$-regular graphs if $d$ is fixed? Do all $d$-regular graphs of order $n$ at least have the
same $\tvps$ up to a factor that depends only on $d$?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}